\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{The Byzantine Generals Problem in Lean~4: The $n \ge 3f + 1$ Lower Bound and the Oral Messages Algorithm $\mathrm{OM}(f)$}
\author{Contributed by Jaden Wong}
\date{December 28, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{ByzantineGenerals.lean}, namespace \texttt{ByzantineGenerals}, 1{,}243 lines, 57{,}624 bytes) of the Byzantine Generals problem over synchronous unauthenticated message-passing networks. Working solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{native\_decide}, no \texttt{unsafe}, and no custom axioms---we machine-check both sides of the classic Pease--Shostak--Lamport fault-tolerance threshold $n \ge 3f + 1$: (i)~a finite subset cardinality library (\texttt{finCount}) and a computable strict-majority voting operator (\texttt{majorityOn}) with uniqueness, soundness, congruence, and default tie-breaking guarantees; (ii)~a general deterministic $R$-round synchronous unauthenticated protocol model (\texttt{SyncProtocol}) with arbitrary Byzantine equivocation tables (\texttt{Adversary}) and Interactive Consistency conditions \textbf{IC1} (Agreement) and \textbf{IC2} (Validity); (iii)~the Pease--Shostak--Lamport 3-general, 1-traitor impossibility theorem (\texttt{impossibility\_3\_1}) via an explicit three-scenario indistinguishability construction over arbitrary decision types with $|V| \ge 2$; (iv)~the general lower bound $n \ge 3f + 1$ for all $n \ge 3$ (\texttt{general\_lower\_bound}) via a 3-group simulation reduction partitioning $\mathrm{Fin}\,n$ into three nonempty groups of size at most $f$ by residue modulo~$3$, together with a sharpness witness showing that $n = 2, f = 1$ is trivially solvable (\texttt{two\_general\_solvable}); (v)~the recursive $(f + 1)$-round Oral Messages algorithm $\mathrm{OM}(f)$ modeled by adversary-inclusive execution trees (\texttt{OMRun}), proving Lamport--Shostak--Pease Lemma~1 (\texttt{om\_ic2}: \textbf{IC2} whenever $|\mathrm{active}| > 2t + k$) and Theorem~1 (\texttt{om\_ic1\_and\_ic2}, \texttt{om\_correct}: both \textbf{IC1} and \textbf{IC2} whenever $n \ge 3f + 1$), combined into an exact necessary-and-sufficient threshold theorem (\texttt{byzantine\_exact\_threshold}); and (vi)~verified concrete witnesses for $n = 4, f = 1$ (loyal commander with equivocating traitor, traitorous commander 2-to-1 splits for both Booleans, and a 3-way tie over $\mathrm{Fin}\,3$ resolving to the default value), plus explicit lower-bound instantiations at $(n, f) = (3, 1)$ and $(6, 2)$. All 28 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, and only standard Lean axioms (26 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; 1 using \texttt{propext} and \texttt{Quot.sound}; and 1 using \texttt{propext}).
\end{abstract}


\section{Introduction}
The Byzantine Generals problem, introduced by Pease, Shostak, and Lamport \cite{psl1980} and popularized by Lamport, Shostak, and Pease \cite{lsp1982}, asks whether a commanding general and $n - 1$ lieutenants communicating over a synchronous, reliable, unauthenticated point-to-point network can agree on a common order when up to $f$ generals are traitors capable of arbitrary equivocation. A protocol achieves \emph{Interactive Consistency} (equivalently, \emph{Byzantine Broadcast}) if it satisfies:
\begin{itemize}
\item[\textbf{IC1}] \textbf{(Agreement)} All loyal lieutenants decide the same value.
\item[\textbf{IC2}] \textbf{(Validity)} If the commander is loyal, every loyal lieutenant decides the value sent by the commander.
\end{itemize}
The fundamental theorem of \cite{psl1980,lsp1982} establishes that without digital signatures or authentication, this problem is solvable for $n \ge 3$ generals if and only if $n \ge 3f + 1$.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{ByzantineGenerals.lean}, namespace \texttt{ByzantineGenerals}). Every definition, combinatorial lemma, simulation reduction, impossibility theorem, correctness proof for $\mathrm{OM}(f)$, and concrete witness is checked directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{native\_decide}, no \texttt{unsafe}, and no custom axioms. The complete verification transcript and \texttt{\#print axioms} audit of 28 key declarations are recorded verbatim in \texttt{anc/verification.log}.

\section{Finite Subset Cardinality and Strict Majority Voting}
\label{sec:prelim}

Working without Mathlib, we represent finite subsets of $\mathrm{Fin}\,n$ as Boolean predicates $S : \mathrm{Fin}\,n \to \mathbb{B}$ and define their cardinality \texttt{finCount S} by structural recursion (\texttt{finCountAux}) over the prefix $k \le n$. Helper combinators \texttt{removeGen S c}, \texttt{interGen S T}, and \texttt{diffGen S T} represent $S \setminus \{c\}$, $S \cap T$, and $S \setminus T$, respectively. We establish extensionality (\texttt{finCount\_ext}), monotonicity (\texttt{finCount\_mono}), disjoint additivity (\texttt{finCount\_add\_disjoint}), singleton cardinality (\texttt{finCount\_single}), membership positivity (\texttt{finCount\_pos\_of\_mem}), complement sum (\texttt{finCount\_add\_compl}), partition splitting (\texttt{finCount\_split}), single-element removal identities (\texttt{finCount\_removeGen\_of\_mem}, \texttt{finCount\_inter\_removeGen\_of\_mem}), and the residue-class upper bound (\texttt{finCountAux\_div3\_le}): whenever $n \le 3f$ and $g \in \mathrm{Fin}\,3$,
\[
|\{i \in \mathrm{Fin}\,n : i < k \land i \bmod 3 = g\}| \le \left\lfloor \frac{k + 2 - g}{3} \right\rfloor.
\]

For any value type $V$ with \texttt{DecidableEq V}, subset $S : \mathrm{Fin}\,n \to \mathbb{B}$, value vector $\mathrm{vals} : \mathrm{Fin}\,n \to V$, and fallback default $\mathrm{dflt} : V$, let
\[
\mathrm{countValOn}\,S\,\mathrm{vals}\,v = |\{i \in S : \mathrm{vals}(i) = v\}|.
\]
The computable search \texttt{findMajAux} scans indices in $\mathrm{Fin}\,n$ for a value $v$ satisfying $2 \cdot \mathrm{countValOn}\,S\,\mathrm{vals}\,v > \mathrm{finCount}\,S$, and \texttt{majorityOn S vals dflt} returns that value if found and \texttt{dflt} otherwise. Because \texttt{majorityOn} is computable, concrete executions of $\mathrm{OM}(1)$ can be evaluated inside the kernel via \texttt{decide} (without \texttt{native\_decide}).

\begin{lemma}[Strict Majority Properties]
For every $S : \mathrm{Fin}\,n \to \mathbb{B}$, $\mathrm{vals}_1, \mathrm{vals}_2 : \mathrm{Fin}\,n \to V$, and $\mathrm{dflt} : V$:
\begin{enumerate}
\item (\texttt{countValOn\_disjoint\_le}) If $v_1 \ne v_2$, then $\mathrm{countValOn}\,S\,\mathrm{vals}_1\,v_1 + \mathrm{countValOn}\,S\,\mathrm{vals}_1\,v_2 \le \mathrm{finCount}\,S$.
\item (\texttt{majority\_unique}) A strict majority value is unique.
\item (\texttt{majorityOn\_sound}) If $2 \cdot \mathrm{countValOn}\,S\,\mathrm{vals}_1\,v > \mathrm{finCount}\,S$, then $\mathrm{majorityOn}\,S\,\mathrm{vals}_1\,\mathrm{dflt} = v$.
\item (\texttt{majorityOn\_congr}) If $\mathrm{vals}_1(i) = \mathrm{vals}_2(i)$ for all $i \in S$, then $\mathrm{majorityOn}\,S\,\mathrm{vals}_1\,\mathrm{dflt} = \mathrm{majorityOn}\,S\,\mathrm{vals}_2\,\mathrm{dflt}$.
\item (\texttt{majorityOn\_of\_loyal\_majority}) If $L \subseteq S$, $2 \cdot \mathrm{finCount}\,L > \mathrm{finCount}\,S$, and $\mathrm{vals}_1(i) = v$ for all $i \in L$, then $\mathrm{majorityOn}\,S\,\mathrm{vals}_1\,\mathrm{dflt} = v$.
\item (\texttt{majorityOn\_none\_eq\_dflt}) If no $v$ satisfies $2 \cdot \mathrm{countValOn}\,S\,\mathrm{vals}_1\,v > \mathrm{finCount}\,S$, then $\mathrm{majorityOn}\,S\,\mathrm{vals}_1\,\mathrm{dflt} = \mathrm{dflt}$.
\end{enumerate}
\end{lemma}

Notably, \texttt{majorityOn\_congr} avoids \texttt{Classical.choice} (using only \texttt{[propext, Quot.sound]}), and \texttt{majorityOn\_none\_eq\_dflt} uses only \texttt{[propext]}.

\section{Synchronous Unauthenticated Model and Conditions IC1--IC2}
\label{sec:model}

Fix $n \ge 1$ generals indexed by $\mathrm{Fin}\,n$, with distinguished commander $\mathrm{cmd}\,n\,h_n = 0$.

\begin{definition}[Synchronous Protocol and Byzantine Execution]
A deterministic $R$-round synchronous unauthenticated protocol (\texttt{SyncProtocol n Val}) specifies a local state type $\mathrm{State}$, a message type $\mathrm{Msg}$, a round count $R \in \mathbb{N}$, initialization maps $\mathrm{initCmd} : \mathrm{Val} \to \mathrm{State}$ and $\mathrm{initLt} : \mathrm{Fin}\,n \to \mathrm{State}$, a message function $\mathrm{send} : \mathbb{N} \to \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathrm{State} \to \mathrm{Msg}$, a state transition $\mathrm{transition} : \mathbb{N} \to \mathrm{Fin}\,n \to \mathrm{State} \to (\mathrm{Fin}\,n \to \mathrm{Msg}) \to \mathrm{State}$, and a decision readout $\mathrm{decide} : \mathrm{Fin}\,n \to \mathrm{State} \to \mathrm{Val}$.

An \emph{adversary} (\texttt{Adversary n Msg}) is an arbitrary table $\mathrm{adv} : \mathbb{N} \to \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathrm{Msg}$. Given a traitor predicate $T : \mathrm{Fin}\,n \to \mathbb{B}$ and commander input $v \in \mathrm{Val}$, the execution \texttt{stateAt} starts at $s_0(0) = \mathrm{initCmd}(v)$ and $s_0(i) = \mathrm{initLt}(i)$ for $i \ne 0$, and evolves in round $r$ via
\[
s_{r+1}(i) = \mathrm{transition}\bigl(r, i, s_r(i), j \mapsto \text{if } T(j) \text{ then } \mathrm{adv}(r, j, i) \text{ else } \mathrm{send}(r, j, i, s_r(j))\bigr).
\]
General $i$'s final output is $\mathrm{finalDecision}(i) = \mathrm{decide}(i, s_R(i))$.
\end{definition}

Because $\mathrm{adv}(r, j, i)$ is completely unconstrained for every traitor $j$ ($T(j) = \mathrm{true}$), every round $r$, and every recipient $i$, traitors may equivocate arbitrarily across recipients and rounds; moreover, any adaptive or computationally unbounded adversary in a deterministic protocol induces a concrete message table $\mathrm{adv}$.

\begin{definition}[IC1, IC2, and Solvability]
For a fixed run $(T, \mathrm{adv}, v)$:
\begin{itemize}
\item \texttt{IC1}: for all $i, j \ne 0$ with $T(i) = T(j) = \mathrm{false}$, $\mathrm{finalDecision}(i) = \mathrm{finalDecision}(j)$.
\item \texttt{IC2}: if $T(0) = \mathrm{false}$, then for all $i \ne 0$ with $T(i) = \mathrm{false}$, $\mathrm{finalDecision}(i) = v$.
\end{itemize}
A protocol satisfies \texttt{SolvesBG hn P f} if both \texttt{IC1} and \texttt{IC2} hold for every $T$ with $\mathrm{finCount}\,T \le f$, every adversary $\mathrm{adv}$, and every input $v \in \mathrm{Val}$.
\end{definition}

\section{The 3-General 1-Traitor Impossibility Theorem}
\label{sec:imp3}

We formalize the Pease--Shostak--Lamport three-scenario indistinguishability argument \cite{psl1980,lsp1982} for $n = 3$ generals $g_0 = 0$ (commander), $g_1 = 1$, $g_2 = 2$, and any value type $\mathrm{Val}$ containing two distinct elements $v_0 \ne v_1$.

Define the three singleton traitor sets $T_A = \{g_2\}$, $T_B = \{g_1\}$, and $T_C = \{g_0\}$ (each of cardinality~$1$ by \texttt{card\_T\_A}, \texttt{card\_T\_B}, \texttt{card\_T\_C}). We construct the state trajectories $(s^A_r, s^B_r, s^C_r)$ jointly by recursion on the round index $r$ (\texttt{scenStates}):
\begin{itemize}
\item \textbf{Scenario~A} ($T_A = \{g_2\}$, input $v_0$): traitor $g_2$ sends to every $i$ the exact message $\mathrm{send}(r, g_2, i, s^B_r(g_2))$ that loyal $g_2$ sends in Scenario~B.
\item \textbf{Scenario~B} ($T_B = \{g_1\}$, input $v_1$): traitor $g_1$ sends to every $i$ the exact message $\mathrm{send}(r, g_1, i, s^A_r(g_1))$ that loyal $g_1$ sends in Scenario~A.
\item \textbf{Scenario~C} ($T_C = \{g_0\}$, input $v_0$): traitor $g_0$ equivocates, sending $\mathrm{send}(r, g_0, g_2, s^B_r(g_0))$ to $g_2$ and $\mathrm{send}(r, g_0, i, s^A_r(g_0))$ to $i \ne g_2$.
\end{itemize}
Explicit adversary tables \texttt{advA}, \texttt{advB}, and \texttt{advC} are extracted from \texttt{scenStates} and proved to reproduce the exact \texttt{stateAt} executions at every round $r$ (\texttt{stateAt\_eq\_scenStates}).

\begin{lemma}[Three-Scenario Indistinguishability, \texttt{scen\_indist}]
For every round $r \in \mathbb{N}$:
\[
s^A_r(g_1) = s^C_r(g_1) \qquad\text{and}\qquad s^B_r(g_2) = s^C_r(g_2).
\]
\end{lemma}
\begin{proof}
By induction on $r$. At $r = 0$, both lieutenants initialize to $\mathrm{initLt}(g_1)$ and $\mathrm{initLt}(g_2)$ in all scenarios. For the step $r \to r + 1$, general $g_1$ receives identical messages from $g_0$ (by definition of Scenario~C), from $g_1$ (by the inductive hypothesis on $g_1$), and from $g_2$ (by the inductive hypothesis on $g_2$) in Scenarios~A and~C, and starts from the same state $s^A_r(g_1) = s^C_r(g_1)$, so $s^A_{r+1}(g_1) = s^C_{r+1}(g_1)$. Symmetrically, general $g_2$ has identical state and inbox in Scenarios~B and~C, so $s^B_{r+1}(g_2) = s^C_{r+1}(g_2)$.
\end{proof}

\begin{theorem}[3-General Impossibility, \texttt{impossibility\_3\_1}]
For any type $\mathrm{Val}$ with $v_0 \ne v_1$ and any protocol $P : \mathrm{SyncProtocol}\,3\,\mathrm{Val}$, $\neg\,\mathrm{SolvesBG}\,h\,P\,1$.
\end{theorem}
\begin{proof}
Suppose $P$ satisfies \texttt{SolvesBG h P 1}. Applying \textbf{IC2} in Scenario~A (where $g_0$ and $g_1$ are loyal and $g_0$ holds $v_0$) gives $\mathrm{decide}(g_1, s^A_R(g_1)) = v_0$. Applying \textbf{IC2} in Scenario~B (where $g_0$ and $g_2$ are loyal and $g_0$ holds $v_1$) gives $\mathrm{decide}(g_2, s^B_R(g_2)) = v_1$. Applying \textbf{IC1} in Scenario~C (where $g_1$ and $g_2$ are both loyal) gives $\mathrm{decide}(g_1, s^C_R(g_1)) = \mathrm{decide}(g_2, s^C_R(g_2))$. By \texttt{scen\_indist} and \texttt{stateAt\_eq\_scenStates}, we conclude $v_0 = v_1$, contradicting $v_0 \ne v_1$.
\end{proof}

Specializing to $\mathrm{Val} = \mathbb{B}$ yields \texttt{impossibility\_3\_1\_bool}.

\section{The General $n \ge 3f + 1$ Lower Bound via Group Simulation}
\label{sec:lower}

To lift 3-general impossibility to arbitrary $n$ and $f$ with $3 \le n \le 3f$, we partition $\mathrm{Fin}\,n$ into three residue classes via $\mathrm{groupOf}\,n\,i = i \bmod 3 \in \mathrm{Fin}\,3$. Because $n \ge 3$, generals $0, 1, 2$ lie in distinct groups $g_0, g_1, g_2$ (\texttt{groupOf\_zero}, \texttt{groupOf\_one}, \texttt{groupOf\_two}); because $n \le 3f$, each group has cardinality at most $f$ (\texttt{group\_card\_le\_f}, proved directly from \texttt{finCountAux\_div3\_le}).

Given any $P : \mathrm{SyncProtocol}\,n\,\mathrm{Val}$, define the simulated 3-general protocol \texttt{simProtocol hn P : SyncProtocol 3 Val}:
\begin{itemize}
\item Super-general $g \in \mathrm{Fin}\,3$ maintains a state array $\mathrm{Fin}\,n \to P.\mathrm{State}$, updating precisely those coordinates $i$ with $\mathrm{groupOf}\,n\,i = g$.
\item Messages are full matrices $\mathrm{Fin}\,n \to \mathrm{Fin}\,n \to P.\mathrm{Msg}$, carrying each simulated sender-to-recipient message from group $g$ to group $h$.
\item Super-general $g$ decides $P.\mathrm{decide}(g, \mathrm{st}(g))$, corresponding to loyal representative $g \in \{0, 1, 2\}$ of group~$g$.
\end{itemize}
Any 3-general traitor set $T_3 : \mathrm{Fin}\,3 \to \mathbb{B}$ and adversary $\mathrm{adv}_3$ lift to \texttt{liftTraitors} ($T(i) = T_3(\mathrm{groupOf}\,n\,i)$) and \texttt{liftAdv} ($\mathrm{adv}(r, j, i) = \mathrm{adv}_3(r, \mathrm{groupOf}\,n\,j, \mathrm{groupOf}\,n\,i)(j, i)$).

\begin{lemma}[Simulation Invariance and Reduction]
Assume $3 \le n \le 3f$ and $P : \mathrm{SyncProtocol}\,n\,\mathrm{Val}$.
\begin{enumerate}
\item (\texttt{liftTraitors\_card\_le}) If $\mathrm{finCount}\,T_3 \le 1$, then $\mathrm{finCount}\,(\mathrm{liftTraitors}\,T_3) \le f$.
\item (\texttt{sim\_state\_eq}) For every round $r$ and every $i \in \mathrm{Fin}\,n$, the state of $i$ maintained inside super-general $\mathrm{groupOf}\,n\,i$ equals $P$'s state at general~$i$ under $(\mathrm{liftTraitors}\,T_3, \mathrm{liftAdv}\,P\,\mathrm{adv}_3)$.
\item (\texttt{sim\_solvesBG\_one}) If \texttt{SolvesBG h P f}, then \texttt{SolvesBG h' (simProtocol hn P) 1}.
\end{enumerate}
\end{lemma}

\begin{theorem}[General Lower Bound, \texttt{general\_lower\_bound}]
For all $n \ge 3$, $f \in \mathbb{N}$, value type $\mathrm{Val}$ with $v_0 \ne v_1$, and protocol $P : \mathrm{SyncProtocol}\,n\,\mathrm{Val}$, if \texttt{SolvesBG h P f} holds, then $n \ge 3f + 1$. Equivalently (\texttt{general\_lower\_bound\_neg}), if $3 \le n \le 3f$, then $\neg\,\mathrm{SolvesBG}\,h\,P\,f$.
\end{theorem}
\begin{proof}
If $n < 3f + 1$, then $n \le 3f$, so \texttt{sim\_solvesBG\_one} yields a 3-general 1-traitor protocol, contradicting \texttt{impossibility\_3\_1}.
\end{proof}

\paragraph{Sharpness of $n \ge 3$.} The hypothesis $n \ge 3$ cannot be dropped: for $n = 2, f = 1$, the 1-round protocol \texttt{twoGenProtocol} in which lieutenant~$1$ simply adopts whatever commander~$0$ sends satisfies \texttt{SolvesBG h (twoGenProtocol dflt) 1} (\texttt{two\_general\_solvable}), because when the commander is a traitor there is only one loyal lieutenant and \textbf{IC1} holds vacuously.

\section{The Recursive Oral Messages Algorithm $\mathrm{OM}(f)$}
\label{sec:om}

To prove sufficiency of $n \ge 3f + 1$, we formalize the $(f + 1)$-round recursive Oral Messages algorithm $\mathrm{OM}(f)$ of \cite{lsp1982}. Rather than flattening the recursive call tree into a complex bit-vector protocol, we represent an execution of $\mathrm{OM}(k)$ on an active subset $\mathrm{active} : \mathrm{Fin}\,n \to \mathbb{B}$ with commander $c$, traitor set $T$, and commander input $v$ as an adversary-inclusive inductive trace \texttt{OMRun n Val T k active c v}:
\begin{itemize}
\item \textbf{Base case} (\texttt{OMRun.base}, $k = 0$, $1$ round): the commander sends $\mathrm{round}_1(j)$ to each lieutenant $j$. The sole constraint \texttt{loyal\_send} requires $\mathrm{round}_1(j) = v$ for all active $j \ne c$ when $T(c) = \mathrm{false}$; when $T(c) = \mathrm{true}$, $\mathrm{round}_1$ is completely arbitrary.
\item \textbf{Inductive step} (\texttt{OMRun.step}, $k + 1$, $k + 2$ rounds): after round~$1$ (constrained only when $T(c) = \mathrm{false}$), each general $i$ initiates a recursive execution \texttt{sub i} of $\mathrm{OM}(k)$ on $\mathrm{active}' = \mathrm{active} \setminus \{c\}$ with commander $i$ and starting value $\mathrm{subVal}(i)$. The constraint \texttt{loyal\_sub} requires $\mathrm{subVal}(i) = \mathrm{round}_1(i)$ when $T(i) = \mathrm{false}$; traitorous lieutenants may both misreport their round-$1$ value and equivocate arbitrarily inside \texttt{sub i}.
\end{itemize}
The round count is \texttt{omRounds k = k + 1}. The decision function \texttt{OMRun.decide dflt} returns $\mathrm{round}_1(j)$ when $k = 0$; when $k + 1$, lieutenant $j$ forms the vector
\[
\mathrm{vals}_j(i) =
\begin{cases}
\mathrm{round}_1(j) & \text{if } i = j,\\
(\mathrm{sub}\,i).\mathrm{decide}\,\mathrm{dflt}\,j & \text{if } i \ne j,
\end{cases}
\]
and outputs $\mathrm{majorityOn}\,\mathrm{active}'\,\mathrm{vals}_j\,\mathrm{dflt}$. We write \texttt{OMIC1 dflt run} and \texttt{OMIC2 dflt run} for the Interactive Consistency conditions restricted to loyal generals in $\mathrm{active} \setminus \{c\}$.

\begin{lemma}[Lamport--Shostak--Pease Lemma~1, \texttt{om\_ic2}]
For all $k, t \in \mathbb{N}$, active set $\mathrm{active}$ with $c \in \mathrm{active}$, traitor set $T$ with $|\mathrm{active} \cap T| \le t$, and execution \texttt{run : OMRun n Val T k active c v}, if $|\mathrm{active}| > 2t + k$, then \texttt{OMIC2 dflt run} holds.
\end{lemma}
\begin{proof}
By induction on $k$. For $k = 0$, if $T(c) = \mathrm{false}$ then \texttt{loyal\_send} directly gives $\mathrm{round}_1(j) = v$ for all active $j \ne c$. For $k + 1$, assume $T(c) = \mathrm{false}$ and let $j \in \mathrm{active}' = \mathrm{active} \setminus \{c\}$ be loyal. Then $|\mathrm{active}'| = |\mathrm{active}| - 1 > 2t + k$ and $|\mathrm{active}' \cap T| \le t$. Let $L = \mathrm{active}' \setminus T$. For every $i \in L$: if $i = j$, then $\mathrm{vals}_j(i) = \mathrm{round}_1(j) = v$ by \texttt{loyal\_send}; if $i \ne j$, then by the inductive hypothesis on \texttt{sub i}, \texttt{loyal\_sub}, and \texttt{loyal\_send}, we obtain $\mathrm{vals}_j(i) = \mathrm{subVal}(i) = \mathrm{round}_1(i) = v$. Since $|\mathrm{active}'| > 2t + k \ge 2t$ and $|L| + |\mathrm{active}' \cap T| = |\mathrm{active}'|$, we have $2|L| > |\mathrm{active}'|$. By \texttt{majorityOn\_of\_loyal\_majority}, lieutenant~$j$ outputs~$v$.
\end{proof}

\begin{theorem}[Correctness of $\mathrm{OM}(f)$, \texttt{om\_ic1\_and\_ic2} and \texttt{om\_correct}]
For all $f \in \mathbb{N}$, if $c \in \mathrm{active}$, $|\mathrm{active} \cap T| \le f$, and $|\mathrm{active}| \ge 3f + 1$, then every \texttt{run : OMRun n Val T f active c v} satisfies both \texttt{OMIC1 dflt run} and \texttt{OMIC2 dflt run}. In particular, over all $n$ generals ($\mathrm{active} = \mathrm{true}$), whenever $n \ge 3f + 1$ and $\mathrm{finCount}\,T \le f$, both \textbf{IC1} and \textbf{IC2} hold.
\end{theorem}
\begin{proof}
By induction on $f$. For $f = 0$, $|\mathrm{active} \cap T| = 0$ forces $T(c) = \mathrm{false}$, so \texttt{loyal\_send} makes every loyal lieutenant decide~$v$, proving both \textbf{IC2} and \textbf{IC1}. For $f + 1$, we split on $T(c)$:
\begin{itemize}
\item \emph{Case 1: $T(c) = \mathrm{false}$ (loyal commander).} Since $|\mathrm{active}| \ge 3(f + 1) + 1 > 2(f + 1) + (f + 1)$, Lemma~1 (\texttt{om\_ic2} with $t = k = f + 1$) yields \textbf{IC2}. Hence every loyal lieutenant decides~$v$, so \textbf{IC1} holds as well.
\item \emph{Case 2: $T(c) = \mathrm{true}$ (traitorous commander).} Then \textbf{IC2} holds vacuously. Since $c \in \mathrm{active} \cap T$, removing $c$ yields $|\mathrm{active}' \cap T| = |\mathrm{active} \cap T| - 1 \le f$ and $|\mathrm{active}'| = |\mathrm{active}| - 1 \ge 3f + 3 \ge 3f + 1$. Thus the inductive hypothesis applies to \texttt{sub l} for every $l \in \mathrm{active}'$. Fix any two loyal lieutenants $i, j \in \mathrm{active}'$. We show $\mathrm{vals}_i(l) = \mathrm{vals}_j(l)$ for every $l \in \mathrm{active}'$:
  \begin{itemize}
  \item If $l = i = j$, both equal $\mathrm{round}_1(i)$.
  \item If $l = i \ne j$, then since $i$ is loyal, \textbf{IC2} for \texttt{sub i} and \texttt{loyal\_sub} give $(\mathrm{sub}\,i).\mathrm{decide}\,\mathrm{dflt}\,j = \mathrm{subVal}(i) = \mathrm{round}_1(i) = \mathrm{vals}_i(i)$.
  \item If $l = j \ne i$, the symmetric argument gives $\mathrm{vals}_i(j) = \mathrm{vals}_j(j)$.
  \item If $l \ne i$ and $l \ne j$, then \textbf{IC1} for \texttt{sub l} gives $(\mathrm{sub}\,l).\mathrm{decide}\,\mathrm{dflt}\,i = (\mathrm{sub}\,l).\mathrm{decide}\,\mathrm{dflt}\,j$.
  \end{itemize}
  By \texttt{majorityOn\_congr}, lieutenants $i$ and $j$ output the exact same majority value. \qedhere
\end{itemize}
\end{proof}

Combining our lower bound and $\mathrm{OM}(f)$ correctness yields the complete threshold characterization:

\begin{theorem}[Exact Byzantine Threshold, \texttt{byzantine\_exact\_threshold}]
For all $n \ge 3$, $f \in \mathbb{N}$, value type $\mathrm{Val}$ with \texttt{DecidableEq Val}, $v_0 \ne v_1$, and default $\mathrm{dflt} \in \mathrm{Val}$:
\begin{enumerate}
\item If some $P : \mathrm{SyncProtocol}\,n\,\mathrm{Val}$ satisfies \texttt{SolvesBG h P f}, then $n \ge 3f + 1$.
\item If $n \ge 3f + 1$, then for every $T$ with $\mathrm{finCount}\,T \le f$, every commander $c$, every input $v$, and every execution trace \texttt{run} of $\mathrm{OM}(f)$, both \texttt{OMIC1 dflt run} and \texttt{OMIC2 dflt run} hold.
\end{enumerate}
\end{theorem}

\section{Non-Vacuity and Verified Concrete Witnesses}
\label{sec:witnesses}

We construct an honest execution generator \texttt{honestOMRun} and prove \texttt{honestOMRun\_nonvacuous}, confirming that \texttt{OMRun} is inhabited for all $n, f, T, c, v$. In addition, we verify four concrete $\mathrm{OM}(1)$ executions for $n = 4, f = 1$ directly inside Lean's kernel via \texttt{decide} together with \texttt{om\_correct}, and two explicit lower-bound instantiations:
\begin{itemize}
\item \textbf{Loyal commander with equivocating traitor} (\texttt{witness\_om1\_loyal\_cmd\_true}): commander~$0$ sends \texttt{true} to all; traitor~$3$ lies in round~$2$ (sending \texttt{false} to~$1$ and \texttt{true} to~$2$); loyal lieutenants $1$ and $2$ both decide \texttt{true}, satisfying \textbf{IC1} and \textbf{IC2}.
\item \textbf{Traitorous commander, 2-to-1 split for \texttt{true}} (\texttt{witness\_om1\_traitor\_cmd\_2to1\_true}): traitor~$0$ sends $(\mathrm{true}, \mathrm{false}, \mathrm{true})$ to lieutenants $(1, 2, 3)$; all three decide \texttt{true} and satisfy \textbf{IC1}.
\item \textbf{Traitorous commander, 2-to-1 split for \texttt{false}} (\texttt{witness\_om1\_traitor\_cmd\_2to1\_false}): traitor~$0$ sends $(\mathrm{true}, \mathrm{false}, \mathrm{false})$ to lieutenants $(1, 2, 3)$; all three decide \texttt{false} and satisfy \textbf{IC1}.
\item \textbf{Traitorous commander, 3-way tie over $\mathrm{Fin}\,3$} (\texttt{witness\_om1\_traitor\_cmd\_3way\_tie}): with default $0$, traitor~$0$ sends $(0, 1, 2)$ to lieutenants $(1, 2, 3)$; no strict majority exists, so all three agree on the default value~$0$ and satisfy \textbf{IC1}.
\item \textbf{Lower-bound instantiations} (\texttt{witness\_lower\_bound\_3\_1}, \texttt{witness\_lower\_bound\_6\_2}): explicit specializations confirming no Boolean protocol solves Byzantine Generals for $(n, f) = (3, 1)$ or $(6, 2)$.
\end{itemize}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{ByzantineGenerals.lean} (1{,}243 lines, 57{,}624 bytes) compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero \texttt{sorry}s, zero \texttt{admit}s, zero \texttt{native\_decide}, zero \texttt{unsafe}, and zero custom axioms. Table~\ref{tab:axioms} lists all 28 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}: 26 depend on \texttt{[propext, Classical.choice, Quot.sound]}, 1 depends on \texttt{[propext, Quot.sound]}, and 1 depends only on \texttt{[propext]}.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Subset partition split & \texttt{finCount\_split} & \texttt{propext, Classical.choice, Quot.sound} \\
Removal cardinality & \texttt{finCount\_removeGen\_of\_mem} & \texttt{propext, Classical.choice, Quot.sound} \\
Traitor removal cardinality & \texttt{finCount\_inter\_removeGen\_of\_mem} & \texttt{propext, Classical.choice, Quot.sound} \\
Disjoint value count bound & \texttt{countValOn\_disjoint\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
Strict majority uniqueness & \texttt{majority\_unique} & \texttt{propext, Classical.choice, Quot.sound} \\
Strict majority soundness & \texttt{majorityOn\_sound} & \texttt{propext, Classical.choice, Quot.sound} \\
Majority congruence & \texttt{majorityOn\_congr} & \texttt{propext, Quot.sound} \\
Loyal majority decision & \texttt{majorityOn\_of\_loyal\_majority} & \texttt{propext, Classical.choice, Quot.sound} \\
Default fallback on tie & \texttt{majorityOn\_none\_eq\_dflt} & \texttt{propext} \\
3-scenario indistinguishability & \texttt{scen\_indist} & \texttt{propext, Classical.choice, Quot.sound} \\
Adversary realization & \texttt{stateAt\_eq\_scenStates} & \texttt{propext, Classical.choice, Quot.sound} \\
3-general impossibility & \texttt{impossibility\_3\_1} & \texttt{propext, Classical.choice, Quot.sound} \\
3-general impossibility (Bool) & \texttt{impossibility\_3\_1\_bool} & \texttt{propext, Classical.choice, Quot.sound} \\
Residue group bound & \texttt{group\_card\_le\_f} & \texttt{propext, Classical.choice, Quot.sound} \\
Lifted traitor bound & \texttt{liftTraitors\_card\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
Simulation state equality & \texttt{sim\_state\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Simulation reduction & \texttt{sim\_solvesBG\_one} & \texttt{propext, Classical.choice, Quot.sound} \\
Lower bound $n \ge 3f + 1$ & \texttt{general\_lower\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
Lower bound (negated) & \texttt{general\_lower\_bound\_neg} & \texttt{propext, Classical.choice, Quot.sound} \\
$n = 2, f = 1$ solvability & \texttt{two\_general\_solvable} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathrm{OM}(k)$ Lemma~1 (\textbf{IC2}) & \texttt{om\_ic2} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathrm{OM}(f)$ Theorem~1 (\textbf{IC1}+\textbf{IC2}) & \texttt{om\_ic1\_and\_ic2} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathrm{OM}(f)$ top-level correctness & \texttt{om\_correct} & \texttt{propext, Classical.choice, Quot.sound} \\
Exact threshold theorem & \texttt{byzantine\_exact\_threshold} & \texttt{propext, Classical.choice, Quot.sound} \\
Honest run non-vacuity & \texttt{honestOMRun\_nonvacuous} & \texttt{propext, Classical.choice, Quot.sound} \\
$n=4$ loyal cmd witness & \texttt{witness\_om1\_loyal\_cmd\_true} & \texttt{propext, Classical.choice, Quot.sound} \\
$n=4$ traitor 2-to-1 witness & \texttt{witness\_om1\_traitor\_cmd\_2to1\_true} & \texttt{propext, Classical.choice, Quot.sound} \\
$n=4$ 3-way tie witness & \texttt{witness\_om1\_traitor\_cmd\_3way\_tie} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of all 28 declarations in \texttt{ByzantineGenerals.lean} (namespace \texttt{ByzantineGenerals}; verbatim transcript in \texttt{anc/verification.log}). Totals: 26 declarations using \texttt{[propext, Classical.choice, Quot.sound]}, 1 using \texttt{[propext, Quot.sound]}, 1 using \texttt{[propext]}, and 0 using \texttt{sorryAx} or custom axioms.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}). No human author is claimed, and this submission is made purely as an open AI-assisted formalization artifact for community review.

\end{document}